\documentclass[11pt]{amsart}
\usepackage[margin=1.04in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Small values and exact lattice intervals for distinct reciprocal sums},pdfauthor={Adan Allen (contributor)}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathcal E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lcm}{\operatorname{lcm}}
\title[Small values of distinct reciprocal sums]{Small values and exact lattice intervals\\ for distinct reciprocal sums}
\author{Adan Allen}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
Choose a value uniformly among the distinct sums of subsets of
$\{1,1/2,\ldots,1/N\}$. Write $L=\log N$ and $T=L^a$ with $0<a<1$ fixed.
For fixed real $b$, the negative logarithm of the probability that the value is at most
$((\log T)^2/4+b\log T)/L$ is asymptotic to $\pi e^{-2b}N/(LT)$.
The same law holds for the least value in a uniformly chosen attainable
fractional part. We also prove that for every $N$ and every practical number
$Q\le N$, the values in each coset of $Q^{-1}\mathbb Z$ form a complete
lattice interval whenever the coset is occupied. A binary construction gives
this finite result and controls the small values needed for the probability estimate.
\end{abstract}
\maketitle

\section{The two results}
For $N\ge1$ let $[N]=\{1,\ldots,N\}$, $H_N=\sum_{j\le N}1/j$ and
\[
 s(A)=\sum_{j\in A}1/j,\qquad
 \E_N=\{s(A):A\subseteq[N]\},\qquad D_N=\lcm(1,\ldots,N).
\]
The empty sum is included. Each rational value occurs once in $\E_N$.
For example, $1/2$ and $1/3+1/6$ contribute just one point. Let $V_N$ be
uniform on $\E_N$. For a positive integer $Q$, call a coset of
$Q^{-1}\Z$ occupied if it meets $\E_N$. Let $M_{N,Q}$ be the minimum
of $\E_N$ in a uniformly chosen occupied coset. Write
$B_N=2^{\lfloor\log_2 N\rfloor}$. All unmarked logarithms are natural.

\begin{theorem}[Lower tail]\label{tail}
Let $L=\log N$, $T=L^a$ with $0<a<1$ fixed, and $b\in\mathbb R$ fixed. For
$X_N=V_N$ or $X_N=M_{N,Q}$ with any integer $1\le Q\le N$,
\begin{equation}\label{law}
 -\log\PP\left(X_N\le \frac{(\log T)^2/4+b\log T}{L}\right)
 \sim \pi e^{-2b}\frac{N}{LT}.
\end{equation}
The estimate is uniform in $Q$.
\end{theorem}
For instance, choosing $a=1/2$ and $b=0$ gives
\[
 \log\frac{|\E_N|}{|\E_N\cap[0,(\log\log N)^2/(16\log N)]|}
 \sim \frac{\pi N}{(\log N)^{3/2}}.
\]
Complementation gives the reflected estimate for $V_N$ near $H_N$.
Uniform sampling of subsets would weight a value by its number of representations.

Call $Q$ practical if every integer in $[Q]$ is a sum of distinct divisors
of $Q$. Put $\sigma(Q)=\sum_{d\mid Q}d$. For $Q\le N$ let $U_Q$ consist of
the integers in $[N]$ that do not divide $Q$. For an occupied coset $C$,
let $l_C,u_C$ be the minimum and maximum of $s(A)$ over $A\subseteq U_Q$
with $s(A)\in C$. Removing the divisors of $Q$ preserves the coset.

\begin{theorem}[Finite intervals]\label{fiber}
For every $N\ge1$, every practical $Q\le N$ and every occupied coset $C$,
\[
 \E_N\cap C=C\cap[l_C,u_C+\sigma(Q)/Q].
\]
\end{theorem}

\subsection*{Context and scope}
The size of $\E_N$ is a classical Egyptian fraction problem. For recent
work and earlier references see Bettin, Greni\'e, Molteni and Sanna
\cite{BGMS}. The large-prime decomposition in the Kominers--Neu project
\cite{KN} separates modular images. The December 2026 preprint
\cite[Theorems 1--3]{D} gives a central membership theorem, an asymptotic
count and the exact finite product for fractional parts. In particular, the top-digit criterion used below is prior work. For fixed $Q$, their central theorem already yields eventual interval
filling. Indeed, for large $N$ every shift by $1/Q$ preserves the tested
top digits, since $Q$ then divides $D_N/\prod_{p\le N}p$. A missing point between two attained ones would
be at least $1/Q$ away from both 0 and $H_N$, so one can take the fixed
central margin $1/(2Q)$. Theorem~\ref{fiber} treats every height,
including $Q$ growing with $N$, and identifies both endpoints. We do not
claim an efficient algorithm for computing these extrema. For practical
numbers in a different Egyptian fraction problem see Eppstein \cite{Epp}.

Chen \cite[Theorem 1.3]{Chen} gives a much shorter modular covering
range than the elementary grid used here. Related entropy and modular
coverage arguments appear in \cite{Entropy,Allen}. The present question
is how many \emph{distinct values} lie in a shrinking interval at zero.
We include all the arithmetic arguments needed below. The proofs do not assume the correctness of any recent preprint.

\subsection*{Proof strategy}
We first work modulo $1/B_N$. Binary choices correct lower prime-power
digits while keeping the mass small. This yields exact intervals and an
estimate for the least point of every such interval. For primes near
$N/T$, a residue uniquely determines a rational row sum. Under uniform
sampling of occupied cosets these rational sums are independent and
uniform on smaller sets $\E_t$. Their Laplace transforms yield the
constant in \eqref{law}. Section~\ref{transfer} controls all remaining
rows by counting the residues that admit representatives of small mass.

\section{Prime rows and binary corrections}\label{rows}
Write $D=D_N$, $B=B_N$. For each odd prime $p\le N$ put
\[
 a_p=\lfloor\log_p N\rfloor,\quad q_p=p^{a_p},\quad t_p=\lfloor N/q_p\rfloor,
 \quad R_p=\{q_pk:1\le k\le t_p\}.
\]
We have $t_p<p$ and $q_p>\sqrt N$ since $pq_p>N$ and $q_p\ge p$.
So the rows $R_p$ are disjoint. Define
\[
 \mathcal C_p=\{s(J)\bmod p:J\subseteq[t_p]\}\subseteq\F_p,\qquad
 w_p(c)=\min\{s(J):J\subseteq[t_p],\ s(J)\equiv c\pmod p\}.
\]
Reduction of a rational number uses the inverse of its denominator
when this is a unit. In $Ds(A)\bmod p$ only $R_p$ contributes, with
multiplier $D/q_p$ on the cofactor sum.

\begin{lemma}[Binary repair]\label{repair}
Let $Q\le N$, $b_2=v_2(Q)$, $f_p=v_p(Q)$.
A coset $z/D+Q^{-1}\Z$ with $z\in\Z$ is occupied if and only if
\begin{equation}\label{criterion}
 c_p=z(D/q_p)^{-1}\bmod p\ \in\mathcal C_p
 \qquad\text{for all odd }p\text{ with } f_p<a_p .
\end{equation}
Given choices in the constrained rows with these digits, all other
constraints can be met using only pure powers of two and the pools below.
The selected odd-prime corrections have total mass bounded above by
\[
 A_N=\frac2N\sum_{\substack{3\le p\le\sqrt N\\ p\ {\rm prime}}}
 (a_p-1)(p-1)<1,\qquad A_N=O(1/\log N)\quad(N\to\infty).
\]
\end{lemma}
\begin{proof}
The congruence is $Ds(A)\equiv z\pmod{D/Q}$, so necessity follows from
the row calculation. For $f_p<j<a_p$ let
$e=\lfloor\log_2(N/p^j)\rfloor$, $r=\lceil\log_2p\rceil$. Reserve
\[
 P_{p,j}=\{p^j2^{e-i}:0\le i<r\}.
\]
Here $2^e\ge2^{r-1}$ since $N/p^j\ge p$. These pools are mutually
disjoint, avoid the divisors of $Q$ and meet no odd top row.
After fixing the rows we may also fix arbitrarily the choices outside
the rows, pools, divisors and pure powers of two.

Process $j=a_p-1,\ldots,f_p+1$. The current residual numerator is
divisible by $p^{a_p-j}$. After division by this power the pool weights
are a common unit times the powers $2^i$ for $0\le i<r$
modulo $p$, with common unit $(D/q_p)2^{-e}$. Use the binary expansion
of the required digit after removing this unit, choosing its representative
$h\in[0,p-1]$. The cost is $h/(p^j2^e)<2(p-1)/N$.
This gains one power of $p$ and changes no other odd coordinate.
Finally the pure powers $2^i$ for $b_2<i\le\log_2 B$ supply all
remaining binary digits, since $D/B$ is odd. Their total mass is at most
$2^{-b_2}$. These rules work with empty ranges.

For $a\ge2$ and $p\ge3$,
$(a-1)(p-1)\le p^{a/2}$. This holds directly for $a=2,3$ and the
left side grows by a factor at most $3/2$ thereafter. Thus each summand
is at most $\sqrt N$, and there are fewer than $\sqrt N/2$ odd primes
up to $\sqrt N$. The bound $\pi(x)\ll x/\log x$ gives the asymptotic
estimate. This also proves sufficiency.
\end{proof}

\begin{corollary}\label{cost}
For a uniformly chosen occupied coset modulo $1/B$, the variables $c_p$
are independent and uniform on $\mathcal C_p$. Pointwise in the coset,
\[
 0\le M_{N,B}-\sum_{p\ {\rm odd},\,p\le N}\frac{w_p(c_p)}{q_p}\le A_N .
\]
\end{corollary}
\begin{proof}
Modulo $D/B$ the Chinese remainder theorem gives exactly
$\prod_{p\ {\rm odd},\,p\le N}p^{a_p-1}$ lifts for each admissible digit
vector, as in \cite[Theorem 3]{D}. Disjoint rows force the lower bound.
For the upper bound take row minimizers, no free terms and the prescribed
repairs. No binary correction is needed for $Q=B$.
\end{proof}

\section{No gaps at finite height}
\begin{proof}[Proof of Theorem~\ref{fiber}]
The subset sums of the divisors of $Q$ cover all integers from zero
to $\sigma(Q)$. Indeed, each divisor in increasing order is at most one
plus the sum of its predecessors, or the first skipped integer would be
at most $Q$ and impossible to represent. Induction gives the assertion.
Under $d\mapsto Q/d$, the available reciprocal sums therefore form
$[0,\sigma(Q)/Q]\cap Q^{-1}\Z$.

First suppose $Q=B$ or $Q$ is practical but not a power of two.
In the latter case $b_2\ge1$ by representability of 2. If $b_2=1$
then $Q\ge6$ and $3\mid Q$ by representability of 3, so
$\sigma(Q)/Q\ge2$. When $b_2\ge2$, the length is at least $7/4$.
For $Q=B\ge2$ it is $2-1/B\ge3/2$, and there is no binary repair.
The case $N=1$ is immediate.

Connect subsets attaining $l_C$ and $u_C$ inside $U_Q$ as follows.
Use the pools in Lemma~\ref{repair} and regard only constrained rows
as blocks. Each remaining denominator outside the pools and pure
powers of two is free individually. Any compatible choice can first
be put in the prescribed binary form, one odd prime at a time, redoing
the binary correction after each replacement. This works because the
other odd coordinates are unchanged. The mass of \emph{all} pools for
one prime is bounded by
\[
 \sum_{j\ge1}p^{-j}\sum_{i\ge0}2^{-i}=2/(p-1)\le1.
\]
Hence these steps cost at most $1+2^{-b_2}$ in absolute difference,
or at most 1 when $Q=B$. This step accounts for arbitrary starting
and ending pool selections.

Between the two prescribed forms change one free term or one constrained
row at a time to its final choice and recompute all corrections. The
row digits are preserved. A row has mass at most $H_{p-1}/p\le1/2$
(by induction starting at $p=3$), and a free term has mass at most $1/3$.
Both old and new odd repairs lie in $[0,A_N]$, so their difference in
absolute value is at most $A_N$. Each step thus changes mass by less than
$3/2+2^{-b_2}$, or less than $3/2$ for $Q=B$. Reverse the endpoint
normalization at the end. In each case the shifts are at most
$\sigma(Q)/Q$. The translated divisor intervals overlap on the same
lattice and connect the two extreme intervals. The opposite containment
follows by separating the divisors in any representation.

If $Q$ is a smaller power of two, each coset modulo $1/Q$ lies in one
coset modulo $1/B$. Intersection of its complete interval with the
coarser lattice gives a complete interval. Its endpoints follow by
removing or adding all divisors of $Q$.
\end{proof}

\subsection*{Counting and choice of lattice}
Let $K_N$ count the distinct fractional parts in $\E_N$. Each occupied
coset for practical $Q\le N$ contains all $Q$ possible fractional parts
of its lattice, since the divisor interval has length at least 1.
There are $K_N/Q$ such cosets. Counting their points and using
complementation, which sends a coset with minimum $l_C$ to one
with maximum $H_N-l_C$, gives the exact identity
\[
 \frac{|\E_N|}{K_N}=H_N-2\EE M_{N,Q}+\frac1Q .
\]
For $N=Q=6$ the sums using denominators 4 and 5 give four different
cosets. Each has $1+\sigma(6)=13$ points, for 52 distinct values in all.

For a lattice close to the finest possible, take $d$ to be the least power of two at least $\sqrt N$
and $Q=d\lfloor N/d\rfloor$. Every odd divisor of $Q$ is at most $d$.
The divisors $2^i$ for $0\le i\le\log_2 d$ already cover
$[0,2d-1]\cap\Z$. Adjoin the remaining divisors by increasing odd part,
then increasing exponent of two. The first in each group is at most $d$
and each subsequent term doubles, so the gapless criterion persists.
Thus $Q$ is practical and $1/Q=1/N+O(N^{-3/2})$. No integer $Q>N$
works for every occupied coset at height $N$, since the coset through
zero contains 1 but misses $1/Q$.

\section{Small representatives and the distribution within a row}
We need quantitative control near zero before taking Laplace transforms.
The following elementary modular estimate suffices.
\begin{lemma}\label{grid}
For every sufficiently large prime $p$, all residues modulo $p$ are
represented by reciprocal sums of mass at most 2 using denominators at
most $C(\log p)^2$ for an absolute $C$.
\end{lemma}
\begin{proof}
Take $y=3\log p$, $P$ the product of odd primes up to $y$, and $d$ the
least power of two at least $y$. By the prime number theorem $P>p$
eventually. For every integer $dP\le k<2dP$ choose
$0\le h_\ell<\ell$ so that $h_\ell P/\ell\equiv k\pmod\ell$ for each
prime $\ell\mid P$. Binary expansion represents $h_\ell/(d\ell)$ with
denominators $\ell 2^i$, $0\le i\le\log_2d$. Their combined mass is
less than 1, as there are at most $d$ primes. The difference from
$k/(dP)$ is a nonnegative multiple of $1/d$ less than 2. Pure powers
of two through $d$ fill it. All denominators are distinct and at most
$dy$, and $p\nmid dP$. The consecutive numerators give every residue.
\end{proof}

\begin{lemma}\label{small}
As $n\to\infty$ the maximum $\eta_n$ of the minima of the occupied
cosets modulo $1/B_n$ satisfies
\[
 \eta_n\ll\frac{(\log\log n)^2}{\log n}.
\]
Consequently $V_n/H_n$ converges in distribution to the uniform law on
$[0,1]$. Uniformly for $2\eta_n/H_n\le u\le 1/2$ and large $n$,
\begin{equation}\label{near}
 \PP(V_n\le uH_n)\gg u .
\end{equation}
\end{lemma}
\begin{proof}
Apply Corollary~\ref{cost} at $n$. For $p\le n^{1/3}$ we have
$1/q_p<p/n$, while $n^{1/3}<p\le\sqrt n$ gives $q_p=p^2$.
The entire contribution of these rows is bounded by
\[
 H_n\left(\frac1n\sum_{k\le n^{1/3}}k+\sum_{k>n^{1/3}}k^{-2}\right)
 \ll n^{-1/3}\log n .
\]

Put $J=\lceil C(\log n)^2\rceil$ with $C$ from Lemma~\ref{grid}.
For $\sqrt n<p\le n/J$ we have $q_p=p$. Dilate the grid denominators
by the largest power of two $d$ with $dJ\le n/p$. Target the residue
$dc_p$ before dilation. The row costs at most $2/(pd)\le4J/n$.
Summing gives $O(1/\log n)$. For $n/J<p\le n$ use entire row masses,
whose sum is at most
\[
 H_J\sum_{n/J<p\le n}1/p\ll (\log J)^2/\log n
\]
by splitting into dyadic intervals and applying the prime counting bound.
The repair error is $O(1/\log n)$.

By complementation the maximum in every occupied coset is at least
$H_n-\eta_n$. By Theorem~\ref{fiber} the ordered values in it are
equally spaced by $1/B_n$. The conditional distribution function after
division by $H_n$ differs from that of a uniform variable on $[0,1]$
by $O((\eta_n+1/B_n)/H_n)$ uniformly in the coset. For \eqref{near}
there are at least $B_n(uH_n-\eta_n)$ points up to $uH_n$ out of at most
$1+B_nH_n$. Both bounds persist under mixing with weights proportional
to coset sizes.
\end{proof}

\section{The rows with injective reduction}
Fix $0<a<1$ and use $L,T$ from Theorem~\ref{tail}. Put
$U=\lfloor L/4\rfloor$. Here and below sums over $p$ are over primes
$p\le N$. For $N/(U+1)<p\le N$ one has $q_p=p$ and
$t=t_p=\lfloor N/p\rfloor\le U$. Reduction modulo $p$ is injective on
$\E_t$ because $D_t H_t<p$ for large $N$, by
$\log D_t\sim t$ and monotonicity. Thus in Corollary~\ref{cost} the
row minima on this range have the laws of independent $V_t$'s.
Define, with $r_p=\lfloor N/p\rfloor$ to exclude proper prime powers,
\[
 S=\sum_{r_p\le U}\frac{w_p(c_p)}p,\qquad
 W(T)=\sum_{r_p\le T}\frac{H_{r_p}}p,\qquad
 n_*=\frac{N}{LT},\qquad Z=\frac L{\log T}\big(S-W(T)/2\big).
\]
The probability space for the row variables is always that of a uniform
occupied coset modulo $1/B_N$.

\begin{lemma}\label{cgf}
For every fixed $v>0$,
\[
 G_N(v)=n_*^{-1}\log\EE e^{-v n_* Z}\longrightarrow
 G(v)=\frac v2\big(\log v+\gamma-1-\log(2\pi)\big),
\]
where $\gamma$ is Euler's constant.
\end{lemma}
\begin{proof}
Put $x_p=N/(pT)$, $t=\lfloor Tx_p\rfloor$ and $y_p=x_pH_t/\log T$.
The summand in $n_*G_N(v)$ for $r_p\le U$ is
\[
 \log\EE\exp(-v y_p V_t/H_t)+(v y_p/2)\ind_{t\le T}.
\]
On each compact subinterval of $(0,\infty)$ the counting measures
$n_*^{-1}\sum_{r_p\le U}\delta_{x_p}$ converge against continuous
test functions to $\dd x/x^2$. Indeed the prime number theorem gives
mass tending to $1/r-1/s$ on $[r,s]$ for fixed $0<r<s$.
There $y_p=x_p+o(1)$ uniformly, and Lemma~\ref{small} gives uniform
convergence of the transforms on compact parameter intervals by their
common Lipschitz bound. The centering cutoff tends to 1 and the limiting
measure has no atom there. The limit on compact intervals therefore
has integrand
\[
 f_v(x)=\log\frac{1-e^{-vx}}{vx}+\frac{vx}2\ind_{x\le1}.
\]

For either tail, every dyadic block $r\le x_p<2r$ meeting the range
contains $O(n_*/r)$ primes, since $\log p\sim L$ throughout.
For $x_p<1/2$ we have $y_p\ll x_p$ and $\EE V_t=H_t/2$ by
complementation. Taylor expansion for a bounded centered variable
gives a summand $O_v(x_p^2)$, hence normalized mass $O_v(\delta)$
below $\delta<1/2$.

For $x_p>K>2$ we have $T\le t\le U$, $y_p\ll_a x_p$ and
\[
 2\eta_t/H_t\le \epsilon_N=C_a
 \frac{(\log\log L)^2}{(\log L)^2}
\]
with a sufficiently large constant. Apply \eqref{near} at
$u=\max(1/x_p,\epsilon_N)$. Restricting the expectation to
$V_t/H_t\le u$ bounds the absolute value of the logarithm by
$O_{a,v}(1+\log x_p+x_p\epsilon_N)$. Summing dyadic blocks gives
\[
 O_{a,v}\left(\frac{1+\log K}{K}+
 \epsilon_N(1+\log(U/T))\right).
\]
The second term tends to zero. Thus the limit is
$\int_0^\infty f_v(x)\dd x/x^2$.

Changing variables yields $G(v)=vG(1)+(v/2)\log v$.
Integrating by parts on either side of 1, including the jump, gives
\[
 G(1)=-\tfrac12+
 \int_0^1\left(\frac1{e^x-1}-\frac1x+\tfrac12\right)\frac{\dd x}x+
 \int_1^\infty\left(\frac1{e^x-1}-\frac1x\right)\frac{\dd x}x.
\]
The sum of the integrals is the constant term of $\Gamma(s)\zeta(s)$
at zero. Indeed in its Mellin integral subtract $1/x-1/2$ on $(0,1)$,
adding $1/(s-1)-1/(2s)$ by continuation. Using the classical identities
$\zeta(0)=-1/2$ and $\zeta'(0)=-\log(2\pi)/2$ gives the constant term
$(\gamma-\log(2\pi))/2$, as required.
\end{proof}

\begin{lemma}\label{tilt}
For every fixed real $c$ and any $c_N\to c$,
\[
 -n_*^{-1}\log\PP(Z\le c_N)\longrightarrow\pi e^{-\gamma-2c}.
\]
\end{lemma}
\begin{proof}
The exponential bound for the probability has normalized logarithm at
most $G_N(v)+v c_N$. The minimum of $G(v)+vc$ is $-v_c/2$ at
$v_c=2\pi e^{-\gamma-2c}$. For the reverse bound take $d<c$ and
$0<\delta<c-d$. Tilt by the density
$\exp(-v_d n_*Z-n_*G_N(v_d))$. Under this law $Z$ lies in
$[d-\delta,d+\delta]$ with probability tending to one. Indeed the two
tail bounds have limiting normalized log upper bounds
\[
 G(v_d\mp h)-G(v_d)\mp h d-h\delta
\]
for the upper and lower tails respectively, negative for small $h>0$
since $G'(v_d)=-d$. Undoing the tilt on the interval gives lower limit
at least $G(v_d)+v_d(d-\delta)$ for the normalized log probability.
Let $\delta\downarrow0$ and then $d\uparrow c$.
\end{proof}

\section{Passing to the full set of distinct values}\label{transfer}
The neglected rows need not be uniformly negligible on the scale
$\log T/L$. It suffices that they can be made negligible at a probability
cost whose negative logarithm is $o(n_*)$.

\begin{lemma}\label{others}
There is an event determined by the digits of rows omitted from $S$, of probability
$\exp(-o(n_*))$, on which $0\le M_{N,B_N}-S=o(\log T/L)$ uniformly.
\end{lemma}
\begin{proof}
First prescribe digit zero for all odd primes $p\le N/L^3$.
By independence the cost in negative log probability is at most
$\sum_{p\le N/L^3}\log p=O(N/L^3)=o(n_*)$. Their minima vanish.

For $p>N/L^3$ with $t=\lfloor N/p\rfloor>U$, we have $t<L^3<p$.
For every residue in $\mathcal C_p$ take one representative in $\E_t$.
Replace it by the minimum in its coset modulo $1/B_t$. The replacement
differs by $k/B_t$ for some integer $0\le k\le B_t H_t$. Thus any
one resulting residue modulo $p$ can come from at most
$1+\lfloor B_t H_t\rfloor$ original residues, since the resulting
residue and $k$ determine the original one. In particular
\[
 \PP(w_p(c_p)\le\eta_t)\ge (1+\lfloor B_t H_t\rfloor)^{-1}.
\]
Imposing these events independently costs
$O(\pi(N/U)\log L)=O(N\log L/L^2)=o(n_*)$ since $a<1$.
On their intersection the corresponding total mass is bounded by
\[
 \max_{U<t<L^3}\eta_t\sum_{N/L^3<p\le N/U}\frac1p
 \ll \frac{(\log\log L)^2}{(\log L)^2}\frac{\log L}{L}
 =o(\log T/L).
\]
Here the prime sum uses dyadic blocks as before. Corollary~\ref{cost}
adds at most $O(1/L)$ in repairs. The reverse inequality $M_{N,B_N}\ge S$
holds everywhere.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{tail}]
Let $m=\lfloor T\rfloor$. Interchanging sums and using the classical
prime number theorem with logarithmic remainder in the reciprocal prime
sum gives
\begin{align*}
 W(T)&=\sum_{k\le m}\frac1k\sum_{N/(m+1)<p\le N/k}\frac1p\\
 &=\frac1L\sum_{k\le m}\frac{\log((m+1)/k)}k+
 O\left(\frac{(1+\log T)^3}{L^2}\right)\\
 &=\frac{(\log T)^2/2+\gamma\log T+O(1)}L.
\end{align*}
Indeed $\sum_{p\le x}1/p=\log\log x+C_0+O(1/\log^2 x)$ by partial
summation with the classical prime number theorem error, and
$\sum_{k\le m}(\log k)/k=(\log m)^2/2+O(1)$ by integral comparison.
Thus the threshold in \eqref{law} equals
$W(T)/2+(b-\gamma/2+o(1))\log T/L$.
For $M_{N,B_N}$ the upper bound on the probability follows from
$M_{N,B_N}\ge S$. For the lower bound intersect the event in
Lemma~\ref{others} with the independent event that $S$ lies below the
threshold reduced by the uniform error there. By Lemma~\ref{tilt} both
bounds give the rate $\pi e^{-\gamma-2(b-\gamma/2)}=\pi e^{-2b}$.

For any $Q\le N$ each occupied coset contributes between 1 and
$1+QH_N$ values. The number of values below or equal to any threshold
is likewise between the number of cosets with minimum at most that
threshold and $(1+QH_N)$ times that number. Hence the probabilities
for $M_{N,Q}$ and $V_N$ differ by a factor at most $1+NH_N$ in either
direction. Its logarithm is $o(n_*)$. Applying this first with $Q=B_N$
and then for arbitrary $Q$ proves \eqref{law}.
\end{proof}

\subsection*{Provenance}
Adan Allen directed the research and selected the questions for
investigation. OpenAI ChatGPT and Codex were used to develop, check
and write the arguments. The mathematical derivations and text are
primarily AI-generated. The checks were AI-assisted and computational.
No independent human verification or formal proof is claimed.

\end{document}